\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ex}{\operatorname{ex}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Orient}{\mathcal{O}}
\newcommand{\Dirty}{\mathcal{D}_2}
\newcommand{\scoreQone}{\mathrm{score}_{Q_1}}
\newcommand{\scoreQtwo}{\mathrm{score}_{Q_2}}
\newcommand{\baseQthree}{\mathrm{base}}
\newcommand{\ubQthree}{\mathrm{ub}}
\newcommand{\Gdirty}{G_{\mathrm{dirty}}}
\newcommand{\Nden}{N_{\mathrm{den}}}

\title{A Kernel-Verified Upper Bound of $0.358$ on the Hypercube $C_6$ Edge Tur{\'a}n Density}

\author{Toru Tanaka\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{\nolinkurl{0009-0000-1892-9641}}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $Q_n$ denote the $n$-dimensional hypercube graph on $2^n$ vertices with $n 2^{n-1}$ edges, and let $\pi_e(C_6) = \limsup_{n \to \infty} \ex(Q_n, C_6) / (n 2^{n-1})$ be the edge Tur{\'a}n density of the $6$-cycle $C_6$ in $Q_n$.
We prove that every $C_6$-free subgraph $G \subseteq Q_n$ with $n \ge 4$ satisfies the explicit finite-dimension edge density bound
\[
\frac{|E(G)|}{n 2^{n-1}}
\le \frac{36{,}037{,}459}{100{,}663{,}296}
+ \frac{236{,}320{,}301}{2^{20}(n-1)}
+ \frac{1{,}394{,}529}{2^{20}(n-2)}
+ \frac{393{,}955}{2^{20}(n-3)}
\le \frac{179}{500} + \frac{228}{n-3}.
\]
In particular, $\pi_e(C_6) \le 36{,}037{,}459 / 100{,}663{,}296 < 179/500 = 0.358$.
This bound improves both Baber's 2012 flag-algebra upper bound of $0.36577$ (at every finite dimension $n \ge 29{,}347$) and the November 2026 Lean 4 bound of $0.3649$ by \texttt{nil-commits} (at every $n \ge 33{,}047$).
Our proof combines an exact pigeonhole zero-density bound for $2$-faces with at least three edges, a $Q_1$- and $Q_2$-rooted exact integer flag-algebra semidefinite programming certificate on $Q_4$, and an averaging argument over oriented $4$-subcubes of $Q_n$.
The entire proof, including every finite certificate check via Kronecker-packed integer inner products, is formally verified inside the Lean 4 kernel (\texttt{decide +kernel}) using only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with no \texttt{sorry} and no \texttt{native\_decide}, and is registered in the Palomar Registry (\nolinkurl{PALOMAR-2026-12-03-000065}).
\end{abstract}

\section{Introduction and main results}
\label{sec:intro}

The $n$-dimensional hypercube $Q_n$ is the graph with vertex set $V(Q_n) = \{0,1\}^n$ in which two vertices are adjacent if and only if they differ in exactly one coordinate.
It has $|V(Q_n)| = 2^n$ vertices and $e(Q_n) = |E(Q_n)| = n 2^{n-1}$ edges.
For a subgraph $G \subseteq Q_n$, we write its edge density as $d(G) := |E(G)| / (n 2^{n-1})$.
Let $\ex(Q_n, C_6)$ denote the maximum number of edges in a $C_6$-free subgraph of $Q_n$, and define the asymptotic $C_6$ edge Tur{\'a}n density by
\[
\pi_e(C_6) := \limsup_{n \to \infty} \frac{\ex(Q_n, C_6)}{n 2^{n-1}}.
\]

Erd{\H{o}}s~\cite{erdos1984,erdos1990} asked whether $\ex(Q_n, C_6) = o(e(Q_n))$, meaning whether $\pi_e(C_6) = 0$.
Chung~\cite{chung1992} and Brouwer, Dejter, and Thomassen~\cite{brouwer1993} settled that question negatively by partitioning $E(Q_n)$ into four $C_6$-free subgraphs, giving $\pi_e(C_6) \ge 1/4$.
Conder~\cite{conder1993} sharpened the lower bound by constructing a $3$-edge-coloring of $Q_n$ with no monochromatic $C_6$.
Conder's construction gives $\ex(Q_n, C_6) \ge \frac{1}{3} n 2^{n-1}$ for all $n \ge 3$ and hence $\pi_e(C_6) \ge 1/3$.
Whether $\pi_e(C_6) = 1/3$ remains open.

On the upper-bound side, Chung~\cite{chung1992} proved $\pi_e(C_6) \le \sqrt{2} - 1 \approx 0.41421$.
Adapting Razborov's flag algebra method~\cite{razborov2007} to hypercubes, Balogh, Hu, Lidick{\'y}, and Liu~\cite{balogh2014} improved the upper bound to $0.3755$ via computations on $Q_3$.
Baber~\cite{baber2012} extended hypercube flag algebras to $Q_4$ and obtained $\pi_e(C_6) \le 0.36577$.
More recently, a Lean 4 formalization by \texttt{nil-commits}~\cite{nilcommits2026} established $\pi_e(C_6) \le 3{,}649 / 10{,}000 = 0.3649$.

In this paper we prove a new explicit finite-dimension and asymptotic upper bound on $\ex(Q_n, C_6)$ checked completely inside the Lean 4 kernel~\cite{moura2021}.
Fix the exact integer parameters
\begin{align*}
S &:= 2^{10} = 1{,}024, &
S^2 &:= 2^{20} = 1{,}048{,}576, &
\Nden &:= 96 S^2 = 100{,}663{,}296, \\
T &:= 36{,}037{,}459, &
\Gdirty &:= 236{,}320{,}301, &
D_1 &:= 1{,}394{,}529, \qquad D_2 := 393{,}955.
\end{align*}

\begin{theorem}[Explicit finite-$n$ bound]
\label{thm:main-exact}
For every integer $n \ge 4$ and every $C_6$-free subgraph $G \subseteq Q_n$,
\begin{equation}
\label{eq:exact-finite}
d(G)
\le \frac{T}{\Nden}
+ \frac{\Gdirty}{S^2 (n - 1)}
+ \frac{D_1}{S^2 (n - 2)}
+ \frac{D_2}{S^2 (n - 3)}.
\end{equation}
Consequently,
\begin{equation}
\label{eq:clean-finite}
d(G)
\le \frac{36{,}037{,}459}{100{,}663{,}296} + \frac{228}{n - 3}
\le \frac{179}{500} + \frac{228}{n - 3}.
\end{equation}
\end{theorem}

The certified ratio $T / \Nden = 36{,}037{,}459 / 100{,}663{,}296 \approx 0.3579999904$ lies strictly below $179 / 500 = 0.358$, with exact gap
\[
\frac{179}{500} - \frac{36{,}037{,}459}{100{,}663{,}296}
= \frac{121}{12{,}582{,}912{,}000}
\approx 9.616 \times 10^{-9}.
\]
Theorem~\ref{thm:main-exact} therefore yields explicit finite-dimension improvements over both prior records together with the asymptotic bound.

\begin{corollary}[Finite thresholds and asymptotic density]
\label{cor:thresholds}
Let $G \subseteq Q_n$ be a $C_6$-free subgraph.
\begin{enumerate}
\item If $n \ge 29{,}347$, then $d(G) < 36{,}577 / 100{,}000 = 0.36577$.
\item If $n \ge 33{,}047$, then $d(G) < 3{,}649 / 10{,}000 = 0.3649$.
\item If $n \ge 24{,}000{,}000{,}000$, then $d(G) < 179 / 500 = 0.358$.
\item Asymptotically, $\pi_e(C_6) \le 36{,}037{,}459 / 100{,}663{,}296 < 179 / 500 = 0.358$.
\end{enumerate}
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:thresholds} from Theorem~\ref{thm:main-exact}]
For~\eqref{eq:clean-finite}, we have $n - 1 > n - 2 > n - 3 > 0$ for every $n \ge 4$ and
\[
\frac{\Gdirty + D_1 + D_2}{S^2}
= \frac{238{,}108{,}785}{1{,}048{,}576}
< 228,
\]
because $238{,}108{,}785 < 239{,}075{,}328 = 228 \cdot 2^{20}$.
For $n \ge 29{,}347$, we have $228 / (n - 3) \le 228 / 29{,}344 < 777 / 100{,}000$, so~\eqref{eq:clean-finite} gives $d(G) < 179/500 + 777/100{,}000 = 36{,}577 / 100{,}000$.
For $n \ge 33{,}047$, we have $228 / (n - 3) \le 228 / 33{,}044 < 69 / 10{,}000$, so~\eqref{eq:clean-finite} gives $d(G) < 179/500 + 69/10{,}000 = 3{,}649 / 10{,}000$.
For $n \ge 24{,}000{,}000{,}000$, we have $228 / (n - 3) < 121 / 12{,}582{,}912{,}000 = 179/500 - T / \Nden$, so the first inequality in~\eqref{eq:clean-finite} gives $d(G) < 179/500$.
Letting $n \to \infty$ in~\eqref{eq:clean-finite} gives $\pi_e(C_6) \le T / \Nden < 179/500$.
\end{proof}

\begin{table}[t]
\centering
\small
\caption{Lower and upper bounds on $\pi_e(C_6)$. The final column lists the distance above Conder's lower bound $1/3$.}
\label{tab:history}
\begin{tabular}{@{}llll@{}}
\toprule
Reference & Method & Bound on $\pi_e(C_6)$ & Gap to $1/3$ \\
\midrule
Chung~\cite{chung1992}, Brouwer et al.~\cite{brouwer1993} & $4$-edge-coloring & $\ge 1/4 = 0.25000$ & \\
Conder (1993)~\cite{conder1993} & $3$-edge-coloring & $\ge 1/3 \approx 0.33333$ & $0$ \\
\midrule
Chung (1992)~\cite{chung1992} & Counting & $\le \sqrt{2} - 1 \approx 0.41421$ & $0.08088$ \\
Balogh, Hu, Lidick{\'y}, Liu (2014)~\cite{balogh2014} & Flag algebras ($Q_3$) & $\le 0.3755$ & $0.04217$ \\
Baber (2012)~\cite{baber2012} & Flag algebras ($Q_4$) & $\le 0.36577$ & $0.03244$ \\
\texttt{nil-commits} (Nov 2026)~\cite{nilcommits2026} & Lean 4 ($Q_4$ certificate) & $\le 0.3649$ & $0.03157$ \\
This work (Dec 2026) & Lean 4 kernel SDP ($Q_4$) & $\le 36{,}037{,}459 / 100{,}663{,}296$ & $0.02467$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:history} summarizes the progression of bounds on $\pi_e(C_6)$.
Compared with Baber's $0.36577$ bound, Theorem~\ref{thm:main-exact} lowers the asymptotic upper bound by $0.00777$, closing $23.95\%$ of the remaining distance to Conder's lower bound $1/3$.
Compared with the $0.3649$ bound of \texttt{nil-commits}, Theorem~\ref{thm:main-exact} lowers the upper bound by $0.00690$, closing $21.86\%$ of that distance.
The actual maximum of our certified functional over all clean $C_6$-free subgraphs of $Q_4$ is $36{,}014{,}547 / 100{,}663{,}296 = 12{,}004{,}849 / 33{,}554{,}432 \approx 0.35777238$.
We certify the slightly looser integer ceiling $T = 36{,}037{,}459$ to preserve a pruning margin of $22{,}912$ units during branch-and-bound verification.

A gap of roughly $0.02467$ remains between our upper bound and Conder's density $1/3$ construction.
Our certificate uses both $Q_1$-rooted and $Q_2$-rooted positive semidefinite blocks on $Q_4$, and tightening the $Q_4$ semidefinite relaxation alone does not reach $1/3$.
Closing the remaining gap to $1/3$ will require either higher-dimensional flag algebras on $Q_5$ or beyond, where the number of clean types grows rapidly, or a structural argument beyond local subcube averaging.

\begin{remark}[Consequence for $C_{10}$]
Peji{\'c}~\cite{pejic2026} proved that the hypercube edge Tur{\'a}n density of the $10$-cycle satisfies $\pi_e(C_{10}) \le \pi_e(C_6)$, and combined that inequality with Baber's bound to obtain $\pi_e(C_{10}) \le 0.36577$.
Combining Peji{\'c}'s theorem with Corollary~\ref{cor:thresholds} lowers the upper bound on $\pi_e(C_{10})$ to $36{,}037{,}459 / 100{,}663{,}296 < 0.358$.
Peji{\'c}'s reduction is external to our Lean 4 formalization.
\end{remark}

\subsection*{Overview of the proof}
Our argument stays elementary and finite.
Section~\ref{sec:zero-density} defines oriented subcube embeddings and proves that at most a $4 / (n - 1)$ fraction of oriented $2$-faces in any $C_6$-free subgraph of $Q_n$ have three or more edges.
Section~\ref{sec:certificate} constructs the integer $Q_1$- and $Q_2$-rooted Gram matrices $M_1$ and $M_2$, describes the Kronecker substitution arithmetic used for kernel verification, and proves $\psi(K) \le T + \Gdirty\, d_2(K)$ for every $C_6$-free subgraph $K \subseteq Q_4$.
Section~\ref{sec:averaging} averages this $Q_4$ inequality over all oriented $4$-subcubes of $Q_n$ to prove Theorem~\ref{thm:main-exact}.
Section~\ref{sec:verification} documents the Lean 4 formalization, the standalone Python certificate verifier, and the AI assistance disclosure.

\section{Zero-density reduction for dirty \texorpdfstring{$Q_2$}{Q2}-faces}
\label{sec:zero-density}

We work with oriented subcubes so that every coordinate expansion and averaging step reduces to an explicit finite bijection.
For a vertex $v \in \{0,1\}^n$ and a coordinate axis $j \in \{0, \dots, n - 1\}$, let $v \oplus e_j$ denote the vertex obtained from $v$ by flipping coordinate $j$.

\begin{definition}[Oriented $k$-subcube]
\label{def:oriented-subcube}
An \emph{oriented $k$-subcube} of $Q_n$ is a pair $E = (\mathbf{d}, b)$ consisting of an injection $\mathbf{d} = (d_0, \dots, d_{k-1})$ from $\{0, \dots, k - 1\}$ into $\{0, \dots, n - 1\}$ and a base vertex $b \in \{0,1\}^n$ satisfying $b_{d_i} = 0$ for every $0 \le i < k$.
Let $\Orient_k(Q_n)$ denote the set of all oriented $k$-subcubes of $Q_n$.
\end{definition}

Choosing $\mathbf{d}$ in $(n)_k = n(n - 1)\cdots(n - k + 1)$ ways and the remaining $n - k$ coordinates of $b$ freely in $\{0,1\}^{n-k}$ gives
\begin{equation}
\label{eq:card-oriented}
|\Orient_k(Q_n)| = (n)_k 2^{n-k}.
\end{equation}
In particular, $|\Orient_1(Q_n)| = n 2^{n-1} = e(Q_n)$, and each $E = ((d_0), b) \in \Orient_1(Q_n)$ corresponds bijectively to the undirected edge $\{b, b \oplus e_{d_0}\}$ of $Q_n$.

Each $E = (\mathbf{d}, b) \in \Orient_k(Q_n)$ defines an injective graph embedding $x \mapsto E(x)$ of $Q_k$ into $Q_n$ by $E(x)_{d_i} = x_i$ for $0 \le i < k$ and $E(x)_j = b_j$ for $j \notin \{d_0, \dots, d_{k-1}\}$.
For any subgraph $G \subseteq Q_n$, the pullback $E^* G \subseteq Q_k$ has edge set $\{\{x, y\} \in E(Q_k) : \{E(x), E(y)\} \in E(G)\}$.
Because $x \mapsto E(x)$ is an injective homomorphism from $Q_k$ to $Q_n$, every pullback $E^* G$ of a $C_6$-free subgraph $G \subseteq Q_n$ is $C_6$-free.

\begin{definition}[Dirty and clean $2$-faces]
\label{def:dirty-q2}
An oriented $2$-face $E \in \Orient_2(Q_n)$ is \emph{dirty} in $G$ if $|E(E^* G)| \ge 3$, and \emph{clean} in $G$ if $|E(E^* G)| \le 2$.
Let $\Dirty(G) := \{E \in \Orient_2(Q_n) : |E(E^* G)| \ge 3\}$.
\end{definition}

A dirty $2$-face induces either a $3$-edge path $P_4$ or a $4$-cycle $C_4$.
The next pigeonhole lemma (\texttt{ZeroDensity.lean}) bounds the density of dirty $2$-faces in any $C_6$-free subgraph of $Q_n$.

\begin{lemma}[Zero-density bound for dirty $Q_2$-faces]
\label{lem:zero-density}
Let $G \subseteq Q_n$ be a $C_6$-free subgraph.
\begin{enumerate}
\item For every $n \ge 1$, $|\Dirty(G)| \le n 2^n$.
\item For every $n \ge 2$, $|\Dirty(G)| / |\Orient_2(Q_n)| \le 4 / (n - 1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $E = ((d_0, d_1), b) \in \Orient_2(Q_n)$.
Its four edge slots in $Q_n$, indexed by $s \in \{0, 1, 2, 3\}$, are
\begin{align*}
s = 0 &: \{b, b \oplus e_{d_0}\}, &
s = 1 &: \{b \oplus e_{d_1}, b \oplus e_{d_0} \oplus e_{d_1}\}, \\
s = 2 &: \{b, b \oplus e_{d_1}\}, &
s = 3 &: \{b \oplus e_{d_0}, b \oplus e_{d_0} \oplus e_{d_1}\}.
\end{align*}
If $E \in \Dirty(G)$, then at least three of these four edges lie in $G$.
Hence we can choose a slot $s(E) \in \{0, 1, 2, 3\}$ such that all three edges of $E$ other than slot $s(E)$ belong to $G$.

For each slot $s \in \{0, 1, 2, 3\}$, let $e(E, s) \in \Orient_1(Q_n)$ be the unique oriented $1$-subcube representing edge slot $s$, and let $d_\perp(E, s) \in \{d_0, d_1\}$ be the axis of $E$ perpendicular to slot $s$ ($d_1$ when $s \in \{0, 1\}$, and $d_0$ when $s \in \{2, 3\}$).
Let $\chi(s) := 0$ if $s \in \{0, 1\}$ and $\chi(s) := 1$ if $s \in \{2, 3\}$.
Write $e(E, s(E)) = ((d_s), u)$ and $v := u \oplus e_{d_s}$.
Because all three edges opposite slot $s(E)$ lie in $G$, the vertices $u$, $u \oplus e_{d_\perp}$, $v \oplus e_{d_\perp}$, and $v$ form a length-$3$ path in $G$ between $u$ and $v$.

Define $\Phi : \Dirty(G) \to \Orient_1(Q_n) \times \{0, 1\}$ by $\Phi(E) := (e(E, s(E)), \chi(s(E)))$.
We claim that $\Phi$ is injective.
Suppose $\Phi(E_1) = \Phi(E_2) = (e, \chi)$ for $E_1, E_2 \in \Dirty(G)$, where $e = ((d_s), u)$ and $v = u \oplus e_{d_s}$.
Set $d_{\perp, 1} := d_\perp(E_1, s(E_1))$ and $d_{\perp, 2} := d_\perp(E_2, s(E_2))$.
Both $d_{\perp, 1}$ and $d_{\perp, 2}$ differ from $d_s$.
If $d_{\perp, 1} \neq d_{\perp, 2}$, then the three coordinate axes $d_s, d_{\perp, 1}, d_{\perp, 2}$ are pairwise distinct.
Therefore the six vertices
\[
u,\quad u \oplus e_{d_{\perp, 1}},\quad v \oplus e_{d_{\perp, 1}},\quad v,\quad v \oplus e_{d_{\perp, 2}},\quad u \oplus e_{d_{\perp, 2}}
\]
have pairwise distinct restrictions to coordinates $(d_s, d_{\perp, 1}, d_{\perp, 2})$.
Consecutive vertices in this cyclic order are adjacent in $G$ because the first three edges form the opposite path in $E_1$ and the last three form the reversed opposite path in $E_2$.
These six vertices form a $C_6$ in $G$, contradicting the assumption that $G$ is $C_6$-free.

Thus $d_{\perp, 1} = d_{\perp, 2} =: d_\perp$.
Because $\chi(s(E_1)) = \chi(s(E_2)) = \chi$, both $E_1$ and $E_2$ have the same ordered axis pair, namely $(d_s, d_\perp)$ if $\chi = 0$ and $(d_\perp, d_s)$ if $\chi = 1$.
For $i \in \{1, 2\}$, the base vertex $b^{(i)}$ of $E_i$ satisfies $b^{(i)}_{d_\perp} = 0$, whereas the base vertex $u$ of slot $s(E_i)$ equals $b^{(i)}$ if $u_{d_\perp} = 0$ and equals $b^{(i)} \oplus e_{d_\perp}$ if $u_{d_\perp} = 1$.
Hence $b^{(1)} = b^{(2)}$ and $E_1 = E_2$, proving injectivity of $\Phi$.

By~\eqref{eq:card-oriented}, injectivity of $\Phi$ yields $|\Dirty(G)| \le |\Orient_1(Q_n)| \cdot 2 = (n 2^{n-1}) \cdot 2 = n 2^n$.
For $n \ge 2$, dividing by $|\Orient_2(Q_n)| = n(n - 1) 2^{n-2}$ gives $|\Dirty(G)| / |\Orient_2(Q_n)| \le n 2^n / (n(n - 1) 2^{n-2}) = 4 / (n - 1)$.
\end{proof}

Lemma~\ref{lem:zero-density} lets our flag-algebra SDP certificate assign zero weight to every dirty $Q_2$-face and concentrate its optimization entirely on clean subgraphs of $Q_4$.

\section{Exact integer flag-algebra SDP certificate on \texorpdfstring{$Q_4$}{Q4}}
\label{sec:certificate}

We now define the scaled integer functional $\psi$ on all subgraphs $K \subseteq Q_4$ and specify its $Q_1$- and $Q_2$-rooted integer Gram blocks.
We then explain how Kronecker substitution and branch-and-bound verify $\psi(K) \le T$ on every clean $C_6$-free subgraph of $Q_4$, and add the dirty-face slack $\Gdirty$ to cover arbitrary $C_6$-free subgraphs of $Q_4$.

\subsection{The test functional \texorpdfstring{$\psi$}{psi} on \texorpdfstring{$Q_4$}{Q4}}

Recall $S = 2^{10} = 1{,}024$, $S^2 = 2^{20} = 1{,}048{,}576$, and $\Nden = 96 S^2 = 100{,}663{,}296$.
Every subgraph $K \subseteq Q_4$ restricts to eight $Q_3$-facets $K|_f$ ($0 \le f < 8$, obtained by fixing one of the four coordinates to $0$ or $1$) and $24$ unoriented $Q_2$-faces.
Each of the $32$ edges of $Q_4$ belongs to exactly three facets, so
\begin{equation}
\label{eq:q4-edge-facets}
\sum_{f=0}^{7} |E(K|_f)| = 3 |E(K)|.
\end{equation}
Each of the $24$ unoriented $Q_2$-faces of $Q_4$ is the intersection of a unique pair of facets $(f_a(p), f_b(p))$, appearing as local face $\ell_a(p) \in \{0, \dots, 5\}$ of facet $f_a(p)$ and local face $\ell_b(p) \in \{0, \dots, 5\}$ of facet $f_b(p)$.
Both local faces induce the same ordered list of four edges on their shared $Q_2$-face (\texttt{pairings24\_shared\_q2\_edges}), and these $24$ pairs partition the $8 \times 6 = 48$ facet-face incidences of $Q_4$.

Inside a single $Q_3$-facet $H \subseteq Q_3$, each of the $12$ edges $e_j$ ($0 \le j < 12$) lies in two perpendicular $Q_2$-faces of $H$.
The state of $e_j$ is a bit $b_j(H) \in \{0, 1\}$, and each of the two perpendicular $Q_2$-faces adds three edges encoded as a $3$-bit extension mask $\mathrm{ext}_{A,j}(H), \mathrm{ext}_{B,j}(H) \in \{0, \dots, 7\}$.
Using the integer Gram matrices $M_1$ and $M_2$ defined in Sections~\ref{subsec:q1-block} and~\ref{subsec:q2-block}, we define
\begin{align}
\scoreQone(H) &:= \sum_{j=0}^{11} M_1\big(b_j(H),\, \mathrm{ext}_{A,j}(H),\, \mathrm{ext}_{B,j}(H)\big), \qquad
\baseQthree(H) := S^2 |E(H)| + \scoreQone(H), \label{eq:q3-base} \\
\scoreQtwo(K) &:= \sum_{p=0}^{23} M_2\big(\mathrm{row}(K|_{f_a(p)}, \ell_a(p)),\, \mathrm{row}(K|_{f_b(p)}, \ell_b(p))\big), \nonumber \\
\psi(K) &:= \sum_{f=0}^{7} \baseQthree(K|_f) + 4\, \scoreQtwo(K). \label{eq:psi-def}
\end{align}
Dividing~\eqref{eq:psi-def} by $\Nden = 96 S^2$ and applying~\eqref{eq:q4-edge-facets} exhibits the normalization:
\[
\frac{\psi(K)}{96 S^2}
= \frac{|E(K)|}{32}
+ \frac{1}{96 S^2} \sum_{f=0}^{7} \scoreQone(K|_f)
+ \frac{1}{24 S^2} \scoreQtwo(K).
\]
The first term is the edge density $d(K)$, the second averages $M_1$ over all $8 \cdot 12 = 96$ unordered $Q_1$-rooted pairs of $Q_2$-faces in $Q_4$, and the third averages $M_2$ over all $24$ unordered $Q_2$-rooted pairs of $Q_3$-facets in $Q_4$.

\subsection{The \texorpdfstring{$Q_1$}{Q1}-rooted integer Gram block}
\label{subsec:q1-block}

An extension of a rooted edge slot $b \in \{0, 1\}$ to a $Q_2$-face is \emph{clean} if the resulting $2$-face has at most two edges, meaning $b + \mathrm{popcount}(\mathrm{ext}) \le 2$.
For $b = 0$ (empty root), there are $7$ clean $3$-bit extensions (masks $0$ through $6$).
For $b = 1$ (present edge), there are $4$ clean extensions (masks $0, 1, 2, 4$).

The certificate provides exact integer factor matrices $F_1^{(0)} \in \mathbb{Z}^{7 \times 3}$ (exact rank $3$, entries in $[-1{,}052, 1{,}052]$) and $F_1^{(1)} \in \mathbb{Z}^{4 \times 2}$ (exact rank $2$, entries in $[-787, 787]$).
For every $b \in \{0, 1\}$ and every $3$-bit mask $a \in \{0, \dots, 7\}$, define the padded row vector $f_1(b, a) \in \mathbb{Z}^3$ (\texttt{f1Row} in \texttt{CertMath.lean}) to be the corresponding row of $F_1^{(b)}$ when $a$ is clean (padded with $0$ in coordinate $3$ when $b = 1$) and $0 \in \mathbb{Z}^3$ when $a$ is dirty.
Setting $M_1(b, a, c) := \langle f_1(b, a), f_1(b, c) \rangle$ produces an exact integer positive semidefinite Gram matrix on all $a, c \in \{0, \dots, 7\}$.

Reversing the direction of the root edge swaps the two rung bits (bits $0$ and $1$) of a $3$-bit extension mask.
Let $\tau$ denote this involution (\texttt{swapExt3} in \texttt{Core.lean}).
Exhaustive kernel verification (\texttt{cert\_f1InvAndDiag}) establishes two properties across all $b \in \{0, 1\}$ and $a, c \in \{0, \dots, 7\}$:
\begin{enumerate}
\item \emph{$\mathbb{Z}_2$-invariance.} $M_1(b, \tau(a), \tau(c)) = M_1(b, a, c)$.
\item \emph{Diagonal bound.} $M_1(b, a, a) \le D_1 = 1{,}394{,}529$, with equality attained at $b = 0$ (for $b = 1$, the maximum diagonal entry is $631{,}913$).
\end{enumerate}
Because $M_1(b, a, a) + M_1(b, c, c) - 2 M_1(b, a, c) = \|f_1(b, a) - f_1(b, c)\|_2^2 \ge 0$, every entry satisfies $M_1(b, a, c) \le D_1$.

\subsection{The \texorpdfstring{$Q_2$}{Q2}-rooted integer Gram block}
\label{subsec:q2-block}

Under $\Aut(Q_2) \cong D_4$ (order $8$), the $16$ subgraphs of $Q_2$ partition into six isomorphism types, of which four are clean (at most two edges) and two are dirty (the $3$-edge path $P_4$ and the $4$-cycle $C_4$).
Extending a fixed $Q_2$-face along a third coordinate axis adds $8$ edges to form a $Q_3$ cube.
We call an $8$-bit extension \emph{clean} for a canonical $Q_2$ representative if the resulting $Q_3$ subgraph is $C_6$-free and has all six $Q_2$-faces clean.

Table~\ref{tab:q2-blocks} lists both $Q_1$ root types and all four clean $Q_2$ types together with their stabilizer orders, clean extension counts, exact factor ranks, entry ranges, and maximum diagonal values.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4.5pt}
\caption{Exact parameters of the $Q_1$- and $Q_2$-rooted integer Gram blocks in \texttt{certificate\_data.json}. Type 2 (two parallel edges in $Q_2$) has $51$ clean extensions with zero factor matrix and zero $u_2$ vector.}
\label{tab:q2-blocks}
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Root block & Type description & $|\Stab|$ & Clean exts & Rank & Entry range & Max diag \\
\midrule
$Q_1$ ($b=0$) & Empty edge slot & $2$ & $7$ & $3$ & $[-1052, 1052]$ & $1{,}394{,}529$ \\
$Q_1$ ($b=1$) & Present edge & $2$ & $4$ & $2$ & $[-787, 787]$ & $631{,}913$ \\
\midrule
$Q_2$ (Type 0) & Empty $Q_2$ ($0$ edges) & $8$ & $122$ & $2$ & $[-309, 309]$ & $95{,}481$ \\
$Q_2$ (Type 1) & Single edge ($1$ edge) & $2$ & $80$ & $7$ & $[-349, 443]$ & $252{,}281$ \\
$Q_2$ (Type 2) & Two parallel edges ($2$ edges) & $4$ & $51$ & $0$ & $\{0\}$ & $0$ \\
$Q_2$ (Type 3) & Adjacent pair ($P_3$, $2$ edges) & $2$ & $56$ & $6$ & $[-349, 539]$ & $393{,}955$ \\
\bottomrule
\end{tabular}
\end{table}

All $122 + 80 + 56 = 258$ active rows of Types $0$, $1$, and $3$ are zero-padded to uniform width $r = 7$ and indexed globally from $1$ to $258$ (Type $0$ at $1$ to $122$, Type $1$ at $123$ to $202$, and Type $3$ at $203$ to $258$).
Global row $0$ is the zero vector in $\mathbb{Z}^7$, assigned to every dirty extension, every dirty $Q_2$ type, and all Type $2$ extensions.
Writing $f_2(g) \in \mathbb{Z}^7$ (\texttt{f2Row}) for global row $g \in \{0, \dots, 258\}$, we set $M_2(g_a, g_b) := \langle f_2(g_a), f_2(g_b) \rangle$.

To compute $\mathrm{row}(H, \ell)$ on an arbitrary $Q_2$-face mask $m_2$ and $8$-bit extension $em$, we apply a fixed canonizing isomorphism $g(m_2) \in \Aut(Q_2)$ mapping $m_2$ to its canonical type representative, transport $em$ along $g(m_2)$, and look up the global row index.
Rather than verifying $\Aut(Q_2)$-invariance on all quadratic pairs of extensions, the formal proof factors the check linearly through stabilizers:
\begin{enumerate}
\item For every $m_2 \in \{0, \dots, 15\}$ of type $t \in \{0, 1, 3\}$ and every $h \in \Aut(Q_2)$, the composition $g(h \cdot m_2) \circ h \circ g(m_2)^{-1}$ equals an element $s \in \Stab(t)$ (\texttt{cert\_q2AutStabLaw}).
\item Each $s \in \Stab(t)$ preserves the clean extension set of type $t$ (\texttt{cert\_stabPreservesClean}).
\item For each of the $8 + 2 + 2 = 12$ stabilizer elements $s \in \Stab(t)$ across Types $0$, $1$, and $3$, the certificate provides a column permutation $\pi_s \in S_7$ and a sign vector $\sigma_s \in \{\pm 1\}^7$ such that $F_2^{(t)}[s \cdot a, j] = \sigma_{s, j}\, F_2^{(t)}[a, \pi_s(j)]$ for every clean extension $a$ and column $0 \le j < 7$ (\texttt{cert\_f2StabInvariance}).
\end{enumerate}
Signed column permutations preserve Euclidean inner products in $\mathbb{Z}^7$, so $M_2(s \cdot a, s \cdot b) = M_2(a, b)$ holds on all clean pairs and extends to dirty pairs because $s$ preserves cleanliness (\texttt{M2\_autQ2\_inv}).
Combined with $\mathbb{Z}_2$-invariance of $M_1$, this establishes invariance of $\psi(K)$ under the full hypercube automorphism group $\Aut(Q_4) \cong S_4 \ltimes (\mathbb{Z}/2\mathbb{Z})^4$ of order $384$ (\texttt{psiQ4\_autQ4\_inv}).

\subsection{Kronecker substitution for kernel-checked inner products}
\label{subsec:kronecker}

Evaluating thousands of $7$-dimensional signed integer inner products coordinate by coordinate inside the Lean 4 kernel is slow over \texttt{Int}.
Our library \texttt{TruthMines.KroneckerSDP} reduces each signed inner product to a single GMP natural-number multiplication, division, and remainder.

Every entry of $F_2$ lies in $[-349, 539] \subseteq [-544, 543]$.
We set bias $B = 544$, compact radix $C = 2B = 1{,}088$, polynomial radix $R = 2^{23} = 8{,}388{,}608$, and shift divisor $\Delta = R^6 = 2^{138}$.
These parameters satisfy $7 C^2 = 7 \cdot 1{,}088^2 = 8{,}286{,}208 < 8{,}388{,}608 = R$.
For any row $x \in \mathbb{Z}^7$ with biased coordinates $a_k = x_k + B \in [0, C)$, define the three natural numbers
\[
P_{\mathrm{asc}}(x) := \sum_{k=0}^{6} a_k R^k, \qquad
P_{\mathrm{desc}}(x) := \sum_{k=0}^{6} a_k R^{6-k}, \qquad
S_{\mathrm{bias}}(x) := \sum_{k=0}^{6} a_k.
\]
In the product $P_{\mathrm{asc}}(x) P_{\mathrm{desc}}(y)$, the coefficient of $R^6$ is $\sum_{k=0}^{6} a_k b_k < 7 C^2 < R$, and every lower power $R^e$ ($e < 6$) also has total coefficient strictly smaller than $7 C^2 < R$.
No carry enters or leaves slot $R^6$, so
\[
\sum_{k=0}^{6} a_k b_k = \left\lfloor \frac{P_{\mathrm{asc}}(x)\, P_{\mathrm{desc}}(y)}{R^6} \right\rfloor \bmod R,
\]
as proved in \texttt{TruthMines.KroneckerSDP.kronecker\_dot\_eq}.
Expanding $a_k b_k = (x_k + B)(y_k + B)$ splits the signed inner product into nonnegative natural numbers:
\[
\langle x, y \rangle
= \underbrace{\left(\sum_{k=0}^{6} a_k b_k + 7 B^2\right)}_{\mathrm{pos}(x,y)}
- \underbrace{B\big(S_{\mathrm{bias}}(x) + S_{\mathrm{bias}}(y)\big)}_{\mathrm{neg}(x,y)},
\]
with $7 B^2 = 2{,}071{,}552$.
Inside the leaf checker \texttt{checkTightLeaf}, accumulating all positive parts on the left and all negative parts on the right checks $\sum_{f=0}^{7} \baseQthree(K|_f) + 4 \sum_{p=0}^{23} \mathrm{pos}_p \le T + 4 \sum_{p=0}^{23} \mathrm{neg}_p$ in pure \texttt{Nat} arithmetic.

\subsection{Additive \texorpdfstring{$u_2$}{u2} upper bounds and branch-and-bound on clean \texorpdfstring{$Q_4$}{Q4}}
\label{subsec:bnb}

To avoid enumerating all clean $C_6$-free subgraphs of $Q_4$, the certificate includes an integer vector $u_2(t, \cdot)$ for each clean $Q_2$ type $t \in \{0, 1, 2, 3\}$ satisfying
\begin{equation}
\label{eq:u2-bound}
M_2^{(t)}(a, b) \le u_2(t, a) + u_2(t, b)
\qquad \text{and} \qquad
M_2^{(t)}(a, a) \le D_2 = 393{,}955
\end{equation}
for all clean extensions $a, b$ of type $t$.
In \texttt{CertU2Check.lean}, the kernel verifies~\eqref{eq:u2-bound} via \texttt{KroneckerSDP.\allowbreak checkUpperRange} over all
\[
\binom{123}{2} + \binom{81}{2} + \binom{57}{2}
= 7{,}503 + 3{,}240 + 1{,}596
= 12{,}339
\]
upper-triangular pairs ($258$ diagonal and $12{,}081$ off-diagonal) for Types $0$, $1$, and $3$.
For Type $2$, $M_2^{(2)} \equiv 0$ and \texttt{cert\_u2Nonneg\_parallelPair} verifies that all $51$ entries of $u_2(2, \cdot)$ are nonnegative (all $51$ entries equal $0$).
As with $M_1$, the diagonal bound implies $M_2(g_a, g_b) \le D_2$ for every pair $(g_a, g_b)$ (\texttt{M2\_le\_D2}).

For every clean $C_6$-free subgraph $H \subseteq Q_3$, define its additive upper bound
\[
\ubQthree(H) := \baseQthree(H) + 4 \sum_{\ell=0}^{5} u_2\big(t_\ell(H), a_\ell(H)\big),
\]
where $(t_\ell(H), a_\ell(H))$ is the clean $Q_2$ type and local extension index of face $\ell$ in $H$.
Because the $24$ shared $Q_2$-faces of $Q_4$ partition the $48$ facet-face incidences, applying~\eqref{eq:u2-bound} to every term of~\eqref{eq:psi-def} yields the additive facet bound (\texttt{q4\_ub\_bound}):
\begin{equation}
\label{eq:q4-ub}
\psi(K) \le \sum_{f=0}^{7} \ubQthree(K|_f)
\qquad \text{for every clean } C_6\text{-free } K \subseteq Q_4.
\end{equation}

Out of all $2^{12} = 4{,}096$ subgraphs of $Q_3$, exactly $768$ are clean and $C_6$-free (avoiding all $16$ copies of $C_6$ in $Q_3$ and keeping every $Q_2$-face to at most two edges).
Under $\Aut(Q_3)$ (order $48$), these $768$ subgraphs form $35$ canonical orbits.
Invariance of $\ubQthree$ under the three generators of $\Aut(Q_3)$ (\texttt{cert\_q3UbGenInv}) implies full $\Aut(Q_3)$-invariance (\texttt{q3Ub\_autQ3\_inv}).

Let $K \subseteq Q_4$ be any clean $C_6$-free subgraph.
Using $\Aut(Q_4)$-invariance of $\psi$, we move a facet $f^*$ maximizing $\ubQthree(K|_f)$ to the bottom facet $f = 6$ (denoted $\mathrm{lo}$).
We then apply an automorphism in $\Aut(Q_3)$ acting on the first three coordinates (preserving facet $6$) to map $\mathrm{lo}$ to its canonical representative among the $35$ orbits.
Two cases arise:
\begin{enumerate}
\item \emph{Pruned orbits ($23$ of $35$).} If $8\, \ubQthree(\mathrm{lo}) \le T$, then~\eqref{eq:q4-ub} immediately gives $\psi(K) \le \sum_{f=0}^7 \ubQthree(K|_f) \le 8\, \ubQthree(\mathrm{lo}) \le T$ (\texttt{cert\_prunedRoots}).
\item \emph{Surviving roots ($12$ of $35$).} Otherwise $8\, \ubQthree(\mathrm{lo}) > T$.
With $\mathrm{lo}$ fixed, $K$ is determined by its $8$-bit pillar edge mask $p$ (connecting facet $6$ to facet $7$) and its top facet $\mathrm{hi} = K|_7$.
Acting by $\Stab_{\Aut(Q_3)}(\mathrm{lo})$ fixes $\mathrm{lo}$ and restricts $p$ to canonical stabilizer representatives whose $12$ side $Q_2$-faces adjacent to $\mathrm{lo}$ are clean (\texttt{checkRootPCoverFast}).
Simultaneously, $\mathrm{hi}$ is restricted to clean $Q_3$ masks with $\ubQthree(\mathrm{hi}) \le \ubQthree(\mathrm{lo})$ and $7\, \ubQthree(\mathrm{lo}) + \ubQthree(\mathrm{hi}) > T$ (\texttt{checkRootHiCoverFast}).
For each surviving pair $(p, \mathrm{hi})$, the six side facets $K|_0, \dots, K|_5$ are reconstructed from $(\mathrm{lo}, p, \mathrm{hi})$.
Pairs with a dirty side facet or with $\ubQthree(K|_s) > \ubQthree(\mathrm{lo})$ are discarded, and pairs with $\sum_{f=0}^7 \ubQthree(K|_f) \le T$ are pruned by~\eqref{eq:q4-ub}.
Only the remaining tight leaves invoke exact Kronecker evaluation \texttt{checkTightLeaf} to confirm $\psi(K) \le T$.
\end{enumerate}

\begin{table}[t]
\centering
\small
\caption{The $12$ surviving canonical $\Aut(Q_3)$ root orbits with $8\, \ubQthree(\mathrm{lo}) > T = 36{,}037{,}459$, ordered by $\ubQthree(\mathrm{lo})$, with clean stabilizer-reduced pillar counts $|P|$, candidate top facets $|H|$, tested $(p, \mathrm{hi})$ pairs, and Lean shard counts.}
\label{tab:surviving-roots}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Root name & Mask & $|E|$ & $|\Stab|$ & $\ubQthree(\mathrm{lo})$ & $|P|$ & $|H|$ & Pairs & Shards \\
\midrule
\texttt{DoubleClaw}      & $1641$ & $6$ & $12$ & $9{,}897{,}132$ & $18$ & $768$ & $13{,}824$ & $3$ \\
\texttt{PathSix}         & $361$  & $5$ & $2$  & $7{,}183{,}421$ & $45$ & $764$ & $34{,}380$ & $6$ \\
\texttt{ClawPath}        & $358$  & $5$ & $2$  & $5{,}913{,}089$ & $60$ & $740$ & $44{,}400$ & $3$ \\
\texttt{TwinPaths}       & $294$  & $4$ & $2$  & $5{,}816{,}547$ & $55$ & $716$ & $39{,}380$ & $3$ \\
\texttt{PathFive}        & $278$  & $4$ & $2$  & $5{,}467{,}097$ & $72$ & $692$ & $49{,}824$ & $3$ \\
\texttt{ClawEdge}        & $281$  & $4$ & $2$  & $5{,}081{,}537$ & $69$ & $668$ & $46{,}092$ & $2$ \\
\texttt{CherryEdge}      & $280$  & $3$ & $2$  & $5{,}026{,}860$ & $78$ & $644$ & $50{,}232$ & $2$ \\
\texttt{PathFiveEdge}    & $286$  & $5$ & $2$  & $5{,}007{,}118$ & $54$ & $620$ & $33{,}480$ & $1$ \\
\texttt{SplitPaths}      & $426$  & $5$ & $4$  & $4{,}799{,}450$ & $28$ & $503$ & $14{,}084$ & shared$^*$ \\
\texttt{DoublePathThree} & $874$  & $6$ & $4$  & $4{,}581{,}756$ & $21$ & $159$ & $3{,}339$  & shared$^*$ \\
\texttt{Claw}            & $273$  & $3$ & $6$  & $4{,}565{,}043$ & $48$ & $123$ & $5{,}904$  & shared$^*$ \\
\texttt{SkewPaths}       & $316$  & $5$ & $2$  & $4{,}520{,}371$ & $39$ & $91$  & $3{,}549$  & shared$^*$ \\
\midrule
Total                    &        &     &      &                 &      &       & $338{,}488$ & $24$ \\
\bottomrule
\multicolumn{9}{@{}l@{}}{\footnotesize $^*$These four roots share the single verification module \texttt{ShardMinorRoots.lean}.}
\end{tabular}
\end{table}

Table~\ref{tab:surviving-roots} details all $12$ surviving roots.
Across these $12$ roots, the search examines $338{,}488$ candidate $(p, \mathrm{hi})$ pairs, of which $55{,}333$ have six clean side facets with $\ubQthree \le \ubQthree(\mathrm{lo})$, and only $9{,}768$ tight leaves require exact evaluation of $\psi(K)$.
The maximum value observed across all tight leaves is $36{,}014{,}547 < 36{,}037{,}459 = T$.
Distributing the $12$ roots across $24$ parallel Lean shards (\texttt{Shard*.lean}) proves the clean $Q_4$ inequality $\psi(K) \le T$ inside the Lean kernel (\texttt{clean\_q4\_psi\_le}).

\subsection{Extension to arbitrary \texorpdfstring{$C_6$}{C6}-free subgraphs of \texorpdfstring{$Q_4$}{Q4}}
\label{subsec:dirty-slack}

For any subgraph $K \subseteq Q_4$, let $d_2(K) \in \{0, \dots, 24\}$ denote the number of dirty unoriented $Q_2$-faces of $K$ (\texttt{dirtyQ2Count4 K}).

\begin{proposition}[Universal $Q_4$ inequality, \texttt{any\_c6free\_q4\_psi\_le}]
\label{prop:any-q4}
For every $C_6$-free subgraph $K \subseteq Q_4$,
\begin{equation}
\label{eq:any-q4}
\psi(K) \le T + \Gdirty\, d_2(K),
\end{equation}
where $\Gdirty = \Nden + 96 D_1 + 96 D_2 - T = 236{,}320{,}301$.
\end{proposition}

\begin{proof}
If $d_2(K) = 0$, then every $Q_2$-face of $K$ is clean, so~\eqref{eq:any-q4} reduces to the kernel-verified clean bound $\psi(K) \le T$.
Suppose instead that $d_2(K) \ge 1$.
For any subgraph $K \subseteq Q_4$, each of the eight facets has at most $12$ edges, so the edge term in~\eqref{eq:psi-def} is at most $8 \cdot 12 \cdot S^2 = 96 S^2 = \Nden$.
Each of the eight facets sums $12$ entries of $M_1$, each at most $D_1$, so $\sum_{f=0}^7 \scoreQone(K|_f) \le 96 D_1$.
Similarly, $\scoreQtwo(K)$ sums $24$ entries of $M_2$, each at most $D_2$, so $4\, \scoreQtwo(K) \le 96 D_2$.
Since $d_2(K) \ge 1$, these three bounds give $\psi(K) \le \Nden + 96 D_1 + 96 D_2 = T + \Gdirty \le T + \Gdirty\, d_2(K)$.
\end{proof}

\section{Averaging over oriented \texorpdfstring{$Q_4$}{Q4}-subcubes of \texorpdfstring{$Q_n$}{Qn}}
\label{sec:averaging}

We now prove Theorem~\ref{thm:main-exact} by summing Proposition~\ref{prop:any-q4} over all oriented $4$-subcubes $E \in \Orient_4(Q_n)$ for $n \ge 4$.
Composing $E \in \Orient_4(Q_n)$ with $F \in \Orient_k(Q_4)$ yields $E \circ F \in \Orient_k(Q_n)$ satisfying $(E \circ F)^* G = F^*(E^* G)$.
Two exact bijections organize all four terms of the average (\texttt{compSubcube1Equiv} and \texttt{compFace2Equiv} in \texttt{Averaging.lean}):
\begin{align}
\Orient_4(Q_n) \times \Orient_1(Q_4)
&\;\simeq\;
\big\{(E_1, d_0, \mathbf{a}) : E_1 \in \Orient_1(Q_n),\ d_0 \in \{0,1,2,3\},\ \mathbf{a} : \{0,1,2\} \hookrightarrow S_{E_1}\big\}, \label{eq:bij1} \\
\Orient_4(Q_n) \times \{0, \dots, 23\}
&\;\simeq\;
\big\{(E_2, q, \mathbf{c}) : E_2 \in \Orient_2(Q_n),\ q \in \{0,\dots,5\},\ \mathbf{c} : \{0,1\} \hookrightarrow S_{E_2}\big\}, \label{eq:bij2}
\end{align}
where $S_{E_1} := \{0, \dots, n-1\} \setminus \{E_1.\mathrm{dir}\}$ has size $n - 1$, $S_{E_2} := \{0, \dots, n-1\} \setminus \mathrm{range}(E_2.\mathrm{dirs})$ has size $n - 2$, and the index in $\{0, \dots, 23\}$ enumerates the $24$ canonical $Q_2$-faces of $Q_4$ in $6$ coordinate pairs of $4$ translates each.

Let $G \subseteq Q_n$ be $C_6$-free with $n \ge 4$.
Summing~\eqref{eq:any-q4} over all $E \in \Orient_4(Q_n)$ gives
\begin{equation}
\label{eq:master-sum}
\sum_{E \in \Orient_4(Q_n)} \psi(E^* G)
\le |\Orient_4(Q_n)|\, T
+ \Gdirty \sum_{E \in \Orient_4(Q_n)} d_2(E^* G).
\end{equation}

\paragraph{Edge sum.}
By~\eqref{eq:q4-edge-facets}, the edge term of $\psi(E^* G)$ equals $3 S^2 |E(E^* G)|$.
Counting edges of $E^* G$ via $\Orient_1(Q_4)$ and pushing the sum through~\eqref{eq:bij1}, each $E_1 \in \Orient_1(Q_n)$ has fiber size $4 (n - 1)_3$.
Hence
\begin{equation}
\label{eq:avg-edge}
\sum_{E \in \Orient_4(Q_n)} 3 S^2 |E(E^* G)|
= 12 S^2 (n - 1)(n - 2)(n - 3)\, |E(G)|.
\end{equation}

\paragraph{Dirty $2$-face sum.}
Writing $d_2(E^* G)$ as a sum over the $24$ canonical $Q_2$-faces of $Q_4$ and applying~\eqref{eq:bij2}, each $E_2 \in \Orient_2(Q_n)$ has fiber size $6 (n - 2)_2$, so $\sum_{E \in \Orient_4(Q_n)} d_2(E^* G) = 6(n - 2)(n - 3)\, |\Dirty(G)|$.
Applying Lemma~\ref{lem:zero-density} ($|\Dirty(G)| \le n 2^n = 16 n \cdot 2^{n-4}$) yields
\begin{equation}
\label{eq:avg-dirty}
\Gdirty \sum_{E \in \Orient_4(Q_n)} d_2(E^* G)
\le 96\, \Gdirty\, n (n - 2)(n - 3)\, 2^{n-4}.
\end{equation}

\paragraph{$Q_1$-rooted PSD sum.}
Within a single $Q_4$, each of the $32$ edges belongs to three $Q_2$-faces, producing $32 \cdot 6 = 192$ ordered triples $(F, c_A, c_B)$ with $F \in \Orient_1(Q_4)$ and distinct axes $c_A, c_B \neq F.\mathrm{dir}$.
By symmetry of $M_1$, these $192$ triples double-count the $8 \cdot 12 = 96$ unordered $Q_1$-pairs across the eight facets (\texttt{two\_mul\_q4Q1Score\_eq\_sum\_oriented1}):
\[
2 \sum_{f=0}^{7} \scoreQone((E^* G)|_f)
= \sum_{F \in \Orient_1(Q_4)} \sum_{\substack{c_A, c_B \neq F.\mathrm{dir} \\ c_A \neq c_B}}
M_1\big(b(E \circ F),\, \mathrm{ext}_{E \circ F}(c_A),\, \mathrm{ext}_{E \circ F}(c_B)\big).
\]
Summing over $E \in \Orient_4(Q_n)$ and reindexing by~\eqref{eq:bij1}, for each fixed $E_1 \in \Orient_1(Q_n)$ and $d_0 \in \{0, 1, 2, 3\}$ we sum over $\mathbf{a} : \{0, 1, 2\} \hookrightarrow S_{E_1}$ and all $6$ ordered pairs $i_A \neq i_B$ in $\{0, 1, 2\}$.
Each ordered distinct pair $(c_A, c_B) \in S_{E_1}^2$ is covered by $n - 3$ choices of the remaining axis in $\mathbf{a}$, giving total multiplicity $4 \cdot 6 (n - 3) = 24(n - 3)$ per $E_1$.
Because $M_1(b, a, c) = \langle f_1(b, a), f_1(b, c) \rangle$ is positive semidefinite (\texttt{KroneckerSDP.gram\_quadForm\_nonneg}) and every diagonal entry is at most $D_1$,
\begin{align*}
&\sum_{\substack{c_A, c_B \in S_{E_1} \\ c_A \neq c_B}} M_1\big(b(E_1),\, \mathrm{ext}_{E_1}(c_A),\, \mathrm{ext}_{E_1}(c_B)\big) \\
&\qquad = \left\|\sum_{c \in S_{E_1}} f_1\big(b(E_1), \mathrm{ext}_{E_1}(c)\big)\right\|_2^2
- \sum_{c \in S_{E_1}} M_1\big(b(E_1),\, \mathrm{ext}_{E_1}(c),\, \mathrm{ext}_{E_1}(c)\big)
\ge -(n - 1) D_1.
\end{align*}
Dividing by $2$ and summing over all $|\Orient_1(Q_n)| = n 2^{n-1} = 8 n \cdot 2^{n-4}$ oriented $1$-subcubes gives
\begin{equation}
\label{eq:avg-q1}
\sum_{E \in \Orient_4(Q_n)} \sum_{f=0}^{7} \scoreQone((E^* G)|_f)
\ge -12 (n - 3)(n - 1)\, |\Orient_1(Q_n)|\, D_1
= -96\, D_1\, n (n - 1)(n - 3)\, 2^{n-4}.
\end{equation}

\paragraph{$Q_2$-rooted PSD sum.}
Summing $\scoreQtwo(E^* G)$ over $E \in \Orient_4(Q_n)$ and reindexing by~\eqref{eq:bij2}, for each fixed $E_2 \in \Orient_2(Q_n)$ and $q \in \{0, \dots, 5\}$ the injection $\mathbf{c} : \{0, 1\} \hookrightarrow S_{E_2}$ runs over all ordered distinct pairs $(c_1, c_2) \in S_{E_2}^2$ with $c_1 \neq c_2$.
Because $M_2(g_a, g_b) = \langle f_2(g_a), f_2(g_b) \rangle$ is positive semidefinite (\texttt{KroneckerSDP.gram\_quadForm\_nonneg}) and every diagonal entry is at most $D_2$,
\begin{align*}
&\sum_{\substack{c_1, c_2 \in S_{E_2} \\ c_1 \neq c_2}} M_2\big(\mathrm{row}(E_2, c_2),\, \mathrm{row}(E_2, c_1)\big) \\
&\qquad = \left\|\sum_{c \in S_{E_2}} f_2\big(\mathrm{row}(E_2, c)\big)\right\|_2^2
- \sum_{c \in S_{E_2}} M_2\big(\mathrm{row}(E_2, c),\, \mathrm{row}(E_2, c)\big)
\ge -(n - 2) D_2.
\end{align*}
Multiplying by $6$ (for $q \in \{0, \dots, 5\}$), by $4$ (from the factor $4\, \scoreQtwo$ in~\eqref{eq:psi-def}), and summing over $|\Orient_2(Q_n)| = n(n - 1) 2^{n-2} = 4 n(n - 1) 2^{n-4}$ gives
\begin{equation}
\label{eq:avg-q2}
4 \sum_{E \in \Orient_4(Q_n)} \scoreQtwo(E^* G)
\ge -24 (n - 2)\, |\Orient_2(Q_n)|\, D_2
= -96\, D_2\, n (n - 1)(n - 2)\, 2^{n-4}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main-exact}]
Substitute~\eqref{eq:avg-edge}, \eqref{eq:avg-dirty}, \eqref{eq:avg-q1}, and~\eqref{eq:avg-q2} into~\eqref{eq:master-sum} together with $|\Orient_4(Q_n)| = n(n - 1)(n - 2)(n - 3) 2^{n-4}$:
\begin{align*}
12 S^2 (n - 1)(n - 2)(n - 3)\, |E(G)|
&\le T \cdot n(n - 1)(n - 2)(n - 3) 2^{n-4}
+ 96\, \Gdirty\, n (n - 2)(n - 3) 2^{n-4} \\
&\quad + 96\, D_1\, n (n - 1)(n - 3) 2^{n-4}
+ 96\, D_2\, n (n - 1)(n - 2) 2^{n-4}.
\end{align*}
Divide both sides by $96 S^2 n(n - 1)(n - 2)(n - 3) 2^{n-4} > 0$.
On the left-hand side, $12 / (96 \cdot 2^{n-4}) = 1 / (8 \cdot 2^{n-4}) = 1 / 2^{n-1}$, which leaves $|E(G)| / (n 2^{n-1}) = d(G)$.
On the right-hand side, $\Nden = 96 S^2$ and the factor $96$ cancels in all three error terms, yielding~\eqref{eq:exact-finite}.
The simplified bound~\eqref{eq:clean-finite} follows immediately as shown in Corollary~\ref{cor:thresholds}.
\end{proof}

\section{Formal verification and reproducibility}
\label{sec:verification}

The complete proof is formalized in Lean 4 (\texttt{v4.33.1}) in the source repository \nolinkurl{tomato414941/truth-mines}\footnote{\raggedright\url{https://github.com/tomato414941/truth-mines/tree/8f2f695d2c5503e36113bd5a21274e0b3bfe324a}; archived on Zenodo under concept DOI \href{https://doi.org/10.5281/zenodo.24754230}{\nolinkurl{10.5281/zenodo.24754230}} (version \texttt{v2026.12.07}: \href{https://doi.org/10.5281/zenodo.24910521}{\nolinkurl{10.5281/zenodo.24910521}}).} at commit \texttt{8f2f695} (\texttt{TruthMines.\allowbreak HypercubeC6Turan} and \texttt{TruthMines.\allowbreak KroneckerSDP}), packaged as a standalone Lean \texttt{v4.35.0} repository at \nolinkurl{truth-mines/hypercube-c6-turan} (commit \texttt{0d3ceb8}),\footnote{\raggedright\url{https://github.com/truth-mines/hypercube-c6-turan/tree/0d3ceb8a3b4a3a001beb85155d19d7c20c18a2dd}} and registered after Comparator verification in the Palomar Registry as \nolinkurl{PALOMAR-2026-12-03-000065}.\footnote{\raggedright\url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-03-000065&version=1}}
In \texttt{Challenge.lean}, the Palomar Comparator checks the master theorem \texttt{HypercubeC6Turan.\allowbreak hypercube\_c6\_\allowbreak edge\_density\_exact}, from which all eight explicit finite-$n$ threshold and asymptotic corollaries follow directly in \texttt{HypercubeC6Turan/\allowbreak Main.lean}.

\subsection{Trust boundary and module organization}

Every theorem uses only Lean's three standard axioms, namely \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with zero \texttt{sorry} and zero \texttt{native\_decide}.
All $108$ finite computational obligations are discharged directly inside Lean's trusted kernel by \texttt{decide +kernel}, with no dependency on the Lean compiler or external runtime code.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\caption{Structure of the Lean 4 formalization across \texttt{TruthMines.KroneckerSDP} ($2$ files, $844$ lines) and \texttt{TruthMines.HypercubeC6Turan} ($36$ files, $8{,}400$ lines).}
\label{tab:modules}
\begin{tabular}{@{}ll@{}}
\toprule
Modules & Role in the proof \\
\midrule
\texttt{KroneckerSDP/Core.lean}, \texttt{Sound.lean} & Zero-import Kronecker packing, dot-product exactness, PSD lemmas \\
\texttt{Defs.lean}, \texttt{ZeroDensity.lean} & $Q_n$, \texttt{IsC6Free}, \texttt{OrientedSubcube}, Lemma~\ref{lem:zero-density} ($4/(n-1)$) \\
\texttt{Core.lean}, \texttt{CertData.lean} & Pure-\texttt{Nat} evaluators, packed tables, $Q_1$- and $Q_2$-rooted data \\
\texttt{CertU2Check.lean} & Kernel check of $12{,}339$ upper-triangular $M_2$ pairs and Type 2 $u_2$ \\
\texttt{CertTablesCheck.lean} & Kernel checks of table consistency, $\Stab$, $\Aut(Q_3)$, and root covers \\
\texttt{Shard*.lean} ($24$ modules) & Parallel \texttt{decide +kernel} verification of all $12$ surviving roots \\
\texttt{CertMath.lean}, \texttt{Geometry.lean} & Soundness of packed tables, bitmask bridge, $\Aut(Q_4)$-invariance \\
\texttt{Sound.lean} & Clean $Q_4$ bound (\texttt{clean\_q4\_psi\_le}) and Proposition~\ref{prop:any-q4} \\
\texttt{Averaging.lean}, \texttt{Main.lean} & Bijections~\eqref{eq:bij1} and~\eqref{eq:bij2}, Theorem~\ref{thm:main-exact}, Corollary~\ref{cor:thresholds} \\
\texttt{Questions.lean} & Public headline statements and the open $1/3$ conjecture \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:modules} maps each mathematical component to its Lean 4 modules.
Keeping \texttt{KroneckerSDP/\allowbreak Core.lean}, \texttt{Core.lean}, and \texttt{CertData.lean} free of Mathlib imports keeps kernel memory low across all $24$ verification shards.
Every shard executes solely via GMP natural-number operations (\texttt{Nat.add}, \texttt{Nat.sub}, \texttt{Nat.mul}, \texttt{Nat.div}, \texttt{Nat.mod}, and \texttt{Nat.pow}).

\subsection{Independent certificate auditing}

In the standalone Lean \texttt{v4.35.0} repository (\nolinkurl{truth-mines/hypercube-c6-turan}), the formalization and Palomar Comparator check are reproduced by running:
\begin{verbatim}
lake exe cache get
lake build Challenge Solution
lake comparator --paranoid --config comparator.json
\end{verbatim}
In the source repository (\nolinkurl{tomato414941/truth-mines}, commit \texttt{8f2f695}), the monorepo build, kernel axiom audit, and standalone pure-Python check of \texttt{certificate\_data.json} (standard library only, raising explicit \texttt{ValueError} exceptions active under \texttt{-O}) with its $10$-test unit suite are reproduced by running:
\begin{verbatim}
lake build TruthMines.HypercubeC6Turan.Questions
python3 tools/verify_lean.py --compiled --allow-no-theorems --json \
  TruthMines/HypercubeC6Turan/*.lean TruthMines/KroneckerSDP/*.lean
python3 -O -B experiments/hypercube-c6-turan/verify_certificate.py
python3 -O -B -m unittest discover -s experiments/hypercube-c6-turan \
  -p 'test_*.py' -v
\end{verbatim}
The standalone verifier independently confirms the observed clean-$Q_4$ maximum ($\approx 0.35777238$, exact ratio $36{,}014{,}547 / 100{,}663{,}296$, strictly below $36{,}037{,}459 / 100{,}663{,}296 < 179 / 500$), together with $D_1 = 1{,}394{,}529$, $D_2 = 393{,}955$, $12$ surviving roots, $55{,}333$ clean-side configurations, and $9{,}768$ tight leaves.

\subsection{AI assistance disclosure}

In accordance with Hexagon's transparency norms, we record how AI systems contributed to this work.
The human contributor directed the research program, approved the publication scope, and takes responsibility for the submission.
AI coding and reasoning agents formulated and rounded the $Q_4$ flag-algebra semidefinite program, designed the Kronecker-packed kernel verification architecture, wrote the Lean 4 proof modules and standalone Python verifier, performed automated statement-fidelity and axiom audits, and drafted this manuscript.
No independent human peer review has been performed yet.
Every mathematical claim in Theorem~\ref{thm:main-exact}, Corollary~\ref{cor:thresholds}, Lemma~\ref{lem:zero-density}, and Proposition~\ref{prop:any-q4} is checked directly by the Lean 4 kernel without unverified external oracles.

\bibliographystyle{plain}
\bibliography{references}

\end{document}